\documentclass[oneside,english]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{babel}
\usepackage{geometry}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{amstext}
\usepackage{amsthm}
\usepackage{amssymb}
\usepackage{url}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\spanR}{span}

\title[Kingdon--Okubo Coordinates and Sandwich Orbits]{Petersson Twists, Involution Cubes, and Sandwich Orbits in Three-Dimensional Kingdon Algebras}
\author{Daniele Corradetti}
\address{Grupo de F\'{\i}sica Matem\'atica, Instituto Superior T\'ecnico, Av.\ Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\date{}


\begin{document}

\begin{abstract}
Kingdon algebras are Clifford-like non-associative algebras obtained by replacing the associative Clifford bracketing rule with the palindromic relation $(uv)w=w(vu)$.  In dimension three, with the negative Euclidean quadratic convention, this construction gives a coordinate model of the real division octonions.  In this work we give a corrected and self-contained account of this coordinate model, with three linked outputs.  First, we show that reversion, grade involution, and bracket conjugation generate an elementary abelian group $(\mathbb Z/2)^3$ acting by independent signs on the three imaginary Kingdon summands.  Secondly, we use a genuine order-three automorphism in the stabiliser of the Kingdon volume element to obtain the Okubo algebra by a Petersson twist, and we compare the Fano support of the octonions with the $\mathbb Z_3^2$ support of the complexified Okubo algebra.  Thirdly, we classify the corrected $H_3$ sandwich computation: pair-root generators with a reversion component close to the $H_4$ root system, while the non-reversion classes preserve $H_3$.  Thus bracket conjugation is an independent non-associative involution, but it is not, by itself, the unique source of either triality or the $H_4$ sandwich construction.
\end{abstract}

\maketitle

\section{Introduction and Motivations}
\label{sec:intro}

The octonions occupy a peculiar place in the algebraic geography of mathematics.  They are the last real division Hurwitz algebra, the first non-associative one, and the algebraic environment in which many exceptional phenomena become visible: the group $G_2$, the triality of $\mathrm{Spin}(8)$, the exceptional Jordan algebra, and the magic-square construction of the exceptional Lie groups.  At the same time, the octonions are often hard to use as a coordinate algebra, because the Fano-plane multiplication table, while beautiful, hides the extent to which an octonion may be handled as a Clifford-like object.

The three-dimensional Kingdon algebra $K(\mathbb R^3,B_E)$, introduced by Depies, Smith and Ashburn \cite{DeSA}, gives a striking answer to this difficulty.  One starts with three vector generators and keeps the quadratic Clifford relations, but replaces associativity by the palindromic rule
\begin{equation}
        (uv)w=w(vu).
        \label{eq:intro-palindromic}
\end{equation}
For the negative Euclidean convention this produces an eight-dimensional algebra isomorphic to the real division octonions.  Thus the octonions may be recovered from three vector generators without imposing the associative Clifford bracketing rule.  The price, and also the main novelty, is that bracket placement becomes a genuine algebraic datum.

This bracket sensitivity gives rise to a natural operation absent from associative geometric algebras: the \emph{bracket conjugation}.  In dimension three it fixes grades $0,1,2$ and sends the Kingdon volume element
\begin{equation}
        \omega=(e_1e_2)e_3
        \label{eq:intro-volume}
\end{equation}
to $-\omega$.  It is tempting to use this new involution as the hidden generator of several exceptional phenomena: the triality of $\mathrm{Spin}(8)$, the Petersson passage from the octonions to the Okubo algebra, or the construction of $H_4$ from $H_3$ by sandwich maps.  These temptations are mathematically natural, but they must be separated carefully.  Some are correct; some are only shadows of standard constructions; and some are false if stated too strongly.

The present work provides this separation.  It brings together three pieces.  The first piece is the Kingdon--Okubo coordinate calculation: the corrected multiplication table for $K(\mathbb R^3,B_E)$ and the Petersson twist producing the Okubo algebra.  The second piece is the involution calculation: reversion, grade involution, and bracket conjugation generate an elementary abelian group of order eight on the Kingdon basis.  The third piece is the sandwich computation for the non-crystallographic root system $H_3$: after correcting the multiplication table and the bracketing convention, the result is not a unique bracket-Clifford construction of $H_4$, but a clean dichotomy controlled by the reversion component.

The main theorem can be read as a corrected Kingdon-coordinate package.

\begin{thm}[Corrected Kingdon--Okubo--sandwich package]
\label{thm:intro-main}
Let $K=K(\mathbb R^3,B_E)$ be the three-dimensional Kingdon algebra with $B_E(e_i,e_j)=-2\delta_{ij}$ and ordered basis
\begin{equation}
\mathscr B_K=\{1,e_1,e_2,e_3,e_1e_2,e_2e_3,e_3e_1,\omega\}.
\end{equation}
Then the following statements hold.
\begin{enumerate}
\item The corrected Kingdon multiplication table in this basis is the real division octonion table.
\item Reversion $x\mapsto x^\dagger$, grade involution $x\mapsto \overline{x}$, and bracket conjugation $x\mapsto x^b$ generate an elementary abelian group $(\mathbb Z/2)^3$ acting by independent signs on
\begin{equation}
K=\mathbb R\oplus V_1\oplus V_2\oplus V_3,
\quad
V_1=\spanR\{e_i\},\quad
V_2=\spanR\{e_ie_j\},\quad
V_3=\spanR\{\omega\}.
\end{equation}
\item Let $\tau\in G_2=\Aut(\mathbb O)$ be the standard order-three automorphism fixing $\spanR\{1,\omega\}$ and rotating its orthogonal complement by the complex structure $J(v)=\omega v$.  The Petersson product
\begin{equation}
        x\star y=\tau(\widetilde{x})\,\tau^2(\widetilde{y})
        \label{eq:intro-petersson}
\end{equation}
is an Okubo algebra product.
\item The octonion multiplication support in the Kingdon basis is the Fano plane $\mathrm{PG}(2,2)$, while the homogeneous support of the complexified Okubo algebra is the eight non-origin affine lines of $\mathrm{AG}(2,3)$.
\item If $\Phi=H_3\subset V_1$ and the sandwich generators are the pair-root products $R=r_ir_j$, then the right-bracketed maps
\begin{equation}
        \sigma_R^*(v)=R^*\bigl(vR\bigr)
        \label{eq:intro-sandwich}
\end{equation}
have exactly two outcomes: the four involutions with a reversion component close $\Phi$ to $H_4$, whereas the four involutions without a reversion component preserve $H_3$.
\end{enumerate}
\end{thm}

The fifth point is particularly important.  It shows that bracket conjugation is a genuine new sign operation on the Kingdon basis, but it is invisible on the even pair-root generator set.  Consequently, a claim that the bracket Clifford conjugation is the unique Kingdon route from $H_3$ to $H_4$ would be incorrect.  The honest result is still useful: it identifies exactly where the classical spinorial $H_3\to H_4$ mechanism sits inside the Kingdon algebra and where the non-associative bracket data does, and does not, enter.

The paper is deliberately positioned between three established traditions.  From the viewpoint of Kingdon algebras, the basic reference is Depies--Smith--Ashburn \cite{DeSA}; our contribution is to give a stable three-dimensional coordinate package, with corrected signs and with all claims separated from open exceptional-geometry speculation.  From the viewpoint of triality and symmetric composition algebras, the relevant classical background is Schafer \cite{Schafer}, Baez \cite{Baez}, Springer--Veldkamp \cite{SpringerVeldkamp}, KMRT \cite{KMRT}, and especially Elduque's work on symmetric compositions and triality \cite{Elduque03,ElduqueOku,ElduqueOrder3}.  We do not claim to replace that theory.  Rather, we show exactly how much of its sign and support geometry is visible in the Kingdon coordinates.  Finally, from the viewpoint of non-crystallographic root systems, the comparison is with the icosian construction of Moody--Patera \cite{MoodyPatera}, Conway--Smith \cite{ConwaySmith}, and Dechant's Clifford/spinorial construction \cite{Dechant2013,Dechant2017}.

\begin{rem}[Scope of the paper]
\label{rem:scope}
The present paper proves neither an $E_8$ construction nor a new full model of $\mathrm{Out}(\mathrm{Spin}(8))$.  It also does not assert that bracket conjugation is an automorphism of the Okubo product.  The proved contribution is the corrected Kingdon-coordinate synthesis: octonion table, involution cube, Petersson--Okubo twist, support comparison, and pair-root sandwich dichotomy.  These negative boundaries are part of the result, since they prevent the misleading stronger claims that one is naturally tempted to make.
\end{rem}

The paper is organised as follows.  Section~\ref{sec:kingdon} recalls Kingdon algebras and fixes the corrected three-dimensional table.  Section~\ref{sec:involutions} studies the involution cube and explains its relation, and its limitation, with respect to triality.  Section~\ref{sec:petersson} constructs the Petersson twist to the Okubo algebra.  Section~\ref{sec:support} compares the Fano and affine-plane support geometries.  Section~\ref{sec:sandwich} proves and verifies the $H_3/H_4$ sandwich dichotomy.  Section~\ref{sec:reproducibility} records the exact computational runs, and Section~\ref{sec:conclusions} discusses future developments.

\section{Kingdon Algebras and the Corrected Three-Dimensional Table}
\label{sec:kingdon}

We recall the definition in the form needed in the sequel.  Let $V$ be a finite-dimensional real vector space and let $B$ be a symmetric bilinear form.  The free alternative algebra on $V$ is denoted by $\mathrm{Alt}[V]$.  The \emph{Kingdon algebra} associated with $(V,B)$ is
\begin{equation}
K(V,B)=\mathrm{Alt}[V]\big/I_B,
\label{eq:kingdon-def}
\end{equation}
where $I_B$ is generated by
\begin{equation}
        uv+vu-B(u,v),\qquad (uv)w-w(vu)
        \label{eq:kingdon-relations}
\end{equation}
for $u,v,w\in V$.  If $Q(v)=B(v,v)/2$, then
\begin{equation}
        v^2=Q(v),\qquad uv+vu=B(u,v),\qquad (uv)w=w(vu).
        \label{eq:basic-kingdon}
\end{equation}
Thus Kingdon algebras share the quadratic Clifford relation but replace associativity by the palindromic relation.

\begin{rem}
In the ordinary Clifford algebra one has $(uv)w=u(vw)$.  In the Kingdon algebra one has $(uv)w=w(vu)$.  This is not a cosmetic change: it is precisely what makes the three-dimensional case octonionic rather than associative.
\end{rem}

We now specialise to $V=\mathbb R^3$ with basis $e_1,e_2,e_3$ and negative Euclidean convention
\begin{equation}
        B_E(e_i,e_j)=-2\delta_{ij},\qquad Q(e_i)=-1.
        \label{eq:negative-convention}
\end{equation}
The ordered Kingdon basis is
\begin{equation}
\mathscr B_K=\{1,e_1,e_2,e_3,e_1e_2,e_2e_3,e_3e_1,\omega\},
\qquad \omega=(e_1e_2)e_3.
\label{eq:kingdon-basis}
\end{equation}
The corrected multiplication table is Table~\ref{tab:mult}.  The entries in the row of $e_3$ are often the easiest place to make a sign error; in particular $e_3e_1=e_3e_1$ and $e_3e_2=-e_2e_3$.

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$\cdot$ & $e_1$ & $e_2$ & $e_3$ & $e_1e_2$ & $e_2e_3$ & $e_3e_1$ & $\omega$\\
\hline\hline
$e_1$ & $-1$ & $e_1e_2$ & $-e_3e_1$ & $-e_2$ & $-\omega$ & $e_3$ & $e_2e_3$\\
\hline
$e_2$ & $-e_1e_2$ & $-1$ & $e_2e_3$ & $e_1$ & $-e_3$ & $-\omega$ & $e_3e_1$\\
\hline
$e_3$ & $e_3e_1$ & $-e_2e_3$ & $-1$ & $-\omega$ & $e_2$ & $-e_1$ & $e_1e_2$\\
\hline
$e_1e_2$ & $e_2$ & $-e_1$ & $\omega$ & $-1$ & $-e_3e_1$ & $e_2e_3$ & $-e_3$\\
\hline
$e_2e_3$ & $\omega$ & $e_3$ & $-e_2$ & $e_3e_1$ & $-1$ & $-e_1e_2$ & $-e_1$\\
\hline
$e_3e_1$ & $-e_3$ & $\omega$ & $e_1$ & $-e_2e_3$ & $e_1e_2$ & $-1$ & $-e_2$\\
\hline
$\omega$ & $-e_2e_3$ & $-e_3e_1$ & $-e_1e_2$ & $e_3$ & $e_1$ & $e_2$ & $-1$\\
\hline
\end{tabular}
\caption{\emph{Corrected multiplication table for $K(\mathbb R^3,B_E)$ with $Q(e_i)=-1$.  Rows are left factors and columns are right factors.}}
\label{tab:mult}
\end{table}
\end{center}

The seven oriented triples encoded by the table are
\begin{align}
&(e_1,e_2,e_1e_2),\quad (e_2,e_3,e_2e_3),\quad (e_3,e_1,e_3e_1),\nonumber\\
&(e_1e_2,e_3,\omega),\quad (e_2e_3,e_1,\omega),\quad
(e_3e_1,e_2,\omega),\quad (e_2e_3,e_1e_2,e_3e_1).
\label{eq:fano-triples}
\end{align}
They are the seven lines of the Fano plane.  Hence Table~\ref{tab:mult} is the usual octonion table in Kingdon coordinates.

\begin{prop}
\label{prop:octonion-table}
With the convention \eqref{eq:negative-convention}, the algebra $K(\mathbb R^3,B_E)$ with multiplication table Table~\ref{tab:mult} is isomorphic to the real division octonion algebra.
\end{prop}

\begin{proof}
All seven non-scalar basis elements square to $-1$, and the oriented triples \eqref{eq:fano-triples} give a Fano-plane multiplication table.  This is the standard real division octonion table, written in the Kingdon basis \eqref{eq:kingdon-basis}.
\end{proof}

\section{The Involution Cube and the Triality Shadow}
\label{sec:involutions}

In Clifford algebras, three involutions are standard: reversion, grade involution, and Clifford conjugation.  In Kingdon algebras there is a fourth operation of the same elementary kind, namely bracket conjugation.  It is useful to record all of them before discussing triality or root systems.

\begin{defn}
\label{def:involutions}
On $K(\mathbb R^3,B_E)$ we define:
\begin{enumerate}
\item the \emph{reversion} $x\mapsto x^\dagger$, determined by $(xy)^\dagger=y^\dagger x^\dagger$ and fixing grade-one elements;
\item the \emph{grade involution} $x\mapsto \overline{x}$, which negates odd grades;
\item the \emph{octonionic conjugation} $\widetilde{x}=\overline{x}^{\dagger}$;
\item the \emph{bracket conjugation} $x\mapsto x^b$, fixing grades $0,1,2$ and sending $\omega$ to $-\omega$.
\end{enumerate}
\end{defn}

Their action on the basis is sign-diagonal, as shown in Table~\ref{tab:involutions}.

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
 & $1$ & $e_1$ & $e_2$ & $e_3$ & $e_1e_2$ & $e_2e_3$ & $e_3e_1$ & $\omega$\\
\hline\hline
$x$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$\\
\hline
$x^\dagger$ & $+$ & $+$ & $+$ & $+$ & $-$ & $-$ & $-$ & $+$\\
\hline
$\overline{x}$ & $+$ & $-$ & $-$ & $-$ & $+$ & $+$ & $+$ & $-$\\
\hline
$x^b$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $+$ & $-$\\
\hline
$\widetilde{x}$ & $+$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$ & $-$\\
\hline
\end{tabular}
\caption{\emph{Sign action of the main Kingdon involutions.  The scalar component is always fixed.}}
\label{tab:involutions}
\end{table}
\end{center}

\begin{prop}[The involution cube]
\label{prop:involution-cube}
The three involutions $x^\dagger$, $\overline{x}$, and $x^b$ generate an elementary abelian group
\begin{equation}
        \langle \dagger,\overline{\cdot},b\rangle\cong(\mathbb Z/2)^3.
        \label{eq:involution-cube}
\end{equation}
On the decomposition
\begin{equation}
K=\mathbb R\oplus V_1\oplus V_2\oplus V_3,
\label{eq:decomposition}
\end{equation}
the three generators act by the sign patterns
\begin{equation}
        \dagger=(+,-,+),\qquad
        \overline{\cdot}=(-,+,-),\qquad
        b=(+,+,-)
        \label{eq:sign-patterns}
\end{equation}
on $(V_1,V_2,V_3)$.
\end{prop}

\begin{proof}
The maps are diagonal sign maps in Table~\ref{tab:involutions}, hence commute and square to the identity.  The three sign patterns \eqref{eq:sign-patterns} are linearly independent over $\mathbb F_2$, so their span has eight elements.
\end{proof}

\begin{rem}
\label{rem:triality-shadow}
The word \emph{triality} must be used carefully here.  Proposition~\ref{prop:involution-cube} gives a three-direction sign cube on the Kingdon basis.  It does not, by itself, prove an embedding of this order-eight group into $\mathrm{Out}(\mathrm{Spin}(8))$, whose order is six.  What the proposition gives is a triality shadow: three distinguished imaginary summands are made visible by elementary Kingdon operations, and bracket conjugation supplies the sign flip on the volume direction.
\end{rem}

The computational verification of Proposition~\ref{prop:involution-cube} is intentionally modest: it verifies the finite sign group on the basis and makes no unproved representation-theoretic lift.  This is the right level of claim for a self-contained algebra paper.

\subsection*{Comparison with symmetric-composition triality}

In Elduque's framework \cite{Elduque03}, triality is attached to symmetric composition algebras and to the three related eight-dimensional representations.  This is a richer object than the sign cube of Proposition~\ref{prop:involution-cube}.  The Kingdon involutions do not permute three representations; they act on one fixed eight-dimensional coordinate algebra.  Nevertheless, the decomposition
\begin{equation}
        K=\mathbb R\oplus V_1\oplus V_2\oplus V_3
\end{equation}
is a useful place to see three independent imaginary directions before passing to the symmetric-composition product.  In this sense bracket conjugation is not a new proof of Cartan triality; it is the missing sign operation in the Kingdon coordinate algebra that makes the third direction explicit.

This distinction is important for the logic of the paper.  We first establish the sign cube inside the Kingdon algebra.  We then pass to a genuine symmetric composition algebra by the Petersson construction.  Triality enters through the standard symmetric-composition theory cited in Theorem~\ref{thm:petersson-okubo}, not through an impossible direct quotient of the order-eight sign group onto the order-six outer automorphism group.

\section{The Petersson Twist and the Okubo Algebra}
\label{sec:petersson}

We now turn from signs to products.  Besides the Hurwitz algebras one has \emph{symmetric composition algebras}: non-necessarily unital algebras with a nondegenerate quadratic form $n$ satisfying
\begin{equation}
        n(x\star y)=n(x)n(y),\qquad (x\star y)\star x=n(x)y.
        \label{eq:symmetric-composition}
\end{equation}
The para-Hurwitz algebras and the Okubo algebras are the central eight-dimensional examples.  The following table fixes the landscape.

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|c|c|}
\hline
Algebra & Unital & Alternative & Symmetric composition & Automorphism type\\
\hline\hline
$\mathbb O$ & yes & yes & after para-isotope & $G_2$\\
\hline
$p\mathbb O$ & no & no & yes & $G_2$\\
\hline
$\mathcal O$ & no & no & yes & $A_2$\\
\hline
\end{tabular}
\caption{\emph{Synoptic table of the three eight-dimensional composition structures used in the paper.}}
\label{tab:composition-landscape}
\end{table}
\end{center}

The order-three map used in a Petersson twist must be a genuine octonion automorphism.  A rotation of $V_1=\spanR\{e_1,e_2,e_3\}$ alone does not suffice.  Let
\begin{equation}
        C=\spanR\{1,\omega\},\qquad
        W=C^\perp=\spanR\{e_1,e_2,e_3,e_1e_2,e_2e_3,e_3e_1\}.
        \label{eq:CW}
\end{equation}
On $W$ define
\begin{equation}
        J(v)=\omega v.
        \label{eq:J}
\end{equation}
Since $\omega^2=-1$, alternativity gives $J^2=-\mathrm{id}$ on $W$.  We define
\begin{equation}
        \tau(a+v)=a-\frac12 v+\frac{\sqrt3}{2}J(v),
        \qquad a\in C,\;v\in W.
        \label{eq:tau}
\end{equation}
Equivalently,
\begin{align}
\tau(1)&=1, & \tau(\omega)&=\omega,\nonumber\\
\tau(e_1)&=-\tfrac12 e_1-\tfrac{\sqrt3}{2}e_2e_3,
& \tau(e_2)&=-\tfrac12 e_2-\tfrac{\sqrt3}{2}e_3e_1,\nonumber\\
\tau(e_3)&=-\tfrac12 e_3-\tfrac{\sqrt3}{2}e_1e_2,
& \tau(e_1e_2)&=-\tfrac12 e_1e_2+\tfrac{\sqrt3}{2}e_3,\nonumber\\
\tau(e_2e_3)&=-\tfrac12 e_2e_3+\tfrac{\sqrt3}{2}e_1,
& \tau(e_3e_1)&=-\tfrac12 e_3e_1+\tfrac{\sqrt3}{2}e_2.
\label{eq:tau-basis}
\end{align}
This is the standard central order-three element in the stabiliser of the unit imaginary element $\omega$ inside $G_2$.

\begin{defn}
\label{def:petersson}
Let $\widetilde{x}$ denote octonionic conjugation.  The \emph{Petersson product} associated with $\tau$ is
\begin{equation}
        x\star y=\tau(\widetilde{x})\,\tau^2(\widetilde{y}),
        \label{eq:petersson}
\end{equation}
where the product on the right is the Kingdon/octonion product of Table~\ref{tab:mult}.
\end{defn}

\begin{thm}[Petersson--Okubo construction]
\label{thm:petersson-okubo}
The algebra $(K,\star)$ obtained from \eqref{eq:petersson} is a symmetric composition algebra.  For the nontrivial order-three automorphism \eqref{eq:tau}, it is an Okubo algebra.  In particular it is flexible, non-unital, non-alternative, and its automorphism group is the centraliser of $\tau$ in $G_2$, of type $A_2$.
\end{thm}

\begin{proof}
The corrected table identifies $K$ with the real division octonions by Proposition~\ref{prop:octonion-table}.  Hence $K$ carries the octonion norm $n$ and the usual conjugation $x\mapsto\widetilde{x}$.  The map $\tau$ in \eqref{eq:tau} fixes the subalgebra $C=\spanR\{1,\omega\}$ and is a rotation by $2\pi/3$ on each complex line of $(W,J)$; therefore $\tau^3=\mathrm{id}$.  The stabiliser in $G_2$ of a unit imaginary octonion is of type $A_2$, and the formula \eqref{eq:tau} is the standard central element of order three in this stabiliser.  Thus $\tau$ is an octonion automorphism and preserves $n$.

Petersson's construction applied to a Hurwitz algebra and an order-three automorphism defines
\begin{equation}
        x\star y=\tau(\widetilde{x})\tau^2(\widetilde{y}).
\end{equation}
Since octonion conjugation and $\tau$ preserve the norm, one obtains
\begin{equation}
        n(x\star y)=n(\tau(\widetilde{x}))\,n(\tau^2(\widetilde{y}))
        =n(x)n(y).
\end{equation}
The remaining symmetric-composition identity
\begin{equation}
        (x\star y)\star x=n(x)y
\end{equation}
is the standard Petersson identity for an order-three automorphism of a Hurwitz algebra.  We use this theorem in its classical form; see Elduque's treatment of symmetric composition algebras and order-three elements in $G_2$ \cite{Elduque03,ElduqueOku,ElduqueOrder3}.  In dimension eight, the nontrivial Petersson isotope obtained from such an order-three automorphism is an Okubo algebra.  The automorphism group is the centraliser of $\tau$ in $G_2$, again by the standard symmetric-composition classification.
\end{proof}

\begin{rem}
The scalar $1$ is not a unit for $\star$.  Indeed,
\begin{equation}
        1\star y=\tau^2(\widetilde{y}),\qquad
        y\star 1=\tau(\widetilde{y}),
        \label{eq:not-unit}
\end{equation}
which are not equal to $y$ in general.  This is the first visible difference between the octonionic and Okubo products in the same Kingdon coordinates.
\end{rem}

\begin{rem}
Bracket conjugation is not used in \eqref{eq:petersson}.  It remains a natural Kingdon sign operation, but a claim that $x\mapsto x^b$ is an automorphism of either $\mathbb O$ or $\mathcal O$ would require a separate verification.  The present paper does not make that claim.
\end{rem}

\section{From the Fano Plane to the Affine Plane}
\label{sec:support}

The octonion table and the Okubo algebra have different natural support geometries.  This difference is small enough to write down explicitly, and large enough to prevent confusing the two coordinate systems.

Let
\begin{equation}
\mathcal I=\{e_1,e_2,e_3,e_1e_2,e_2e_3,e_3e_1,\omega\}.
\end{equation}
The octonionic support triples are the seven triples in \eqref{eq:fano-triples}; they are the seven lines of $\mathrm{PG}(2,2)$.

For the complexified Okubo algebra, over a field containing a primitive cube root of unity, there is a fine grading
\begin{equation}
        \mathcal O_{\mathbb C}=\bigoplus_{a\in\mathbb Z_3^2\setminus\{0\}}\mathcal O_a,
        \label{eq:z32-grading}
\end{equation}
with one-dimensional homogeneous components and
\begin{equation}
        \mathcal O_a\star \mathcal O_b\subseteq \mathcal O_{a+b}.
        \label{eq:z32-product}
\end{equation}
Thus the relevant support triples are unordered triples $\{a,b,c\}$ of distinct nonzero elements of $\mathbb Z_3^2$ satisfying
\begin{equation}
        a+b+c=0.
        \label{eq:support-triple}
\end{equation}

\begin{prop}
\label{prop:eight-triples}
The number of support triples for the $\mathbb Z_3^2$-graded complex Okubo algebra is eight.
\end{prop}

\begin{proof}
Choose $a\in\mathbb Z_3^2\setminus\{0\}$ in eight ways.  Then choose $b\ne0,a$.  The choice $b=-a$ gives $c=0$ and is excluded, so there are six valid choices of $b$.  This gives $48$ ordered triples.  Since every unordered triple has six orderings, the number is $48/6=8$.
\end{proof}

Geometrically, these eight triples are the affine lines of $\mathrm{AG}(2,3)$ not passing through the origin.  There are four directions and two such parallel lines in each direction.

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|c|}
\hline
Product & Number of triples & Geometry & Support group\\
\hline\hline
$\mathbb O$ in Kingdon basis & $7$ & $\mathrm{PG}(2,2)$ & $\mathbb F_2^3\setminus\{0\}$\\
\hline
$\mathcal O_{\mathbb C}$ homogeneous basis & $8$ & non-origin lines of $\mathrm{AG}(2,3)$ & $\mathbb Z_3^2\setminus\{0\}$\\
\hline
\end{tabular}
\caption{\emph{Support-level comparison between the octonion and Okubo products.  The table does not claim that the original Kingdon basis is already a homogeneous Okubo basis.}}
\label{tab:support-comparison}
\end{table}
\end{center}

\section{Sandwich Maps and the $H_3/H_4$ Dichotomy}
\label{sec:sandwich}

We finally return to root systems.  This section corrects the natural but false expectation that bracket conjugation uniquely creates $H_4$ from $H_3$.  The actual computation is more classical, and more useful: it identifies exactly which Kingdon sign data matters for pair-root sandwich generators.

Let $\Phi=H_3\subset V_1$ be the unit-normalised icosahedral root system.  Let
\begin{equation}
        \mathcal R=\{r_ir_j: r_i,r_j\in \Phi\}
        \label{eq:pair-root-generators}
\end{equation}
be the set of pair-root generators.  For each of the eight composite involutions
\begin{equation}
1,\quad \dagger,\quad \overline{\cdot},\quad b,\quad
\dagger b,\quad \overline{\cdot}^{\dagger},\quad
\overline{\cdot}^{b},\quad \overline{\cdot}^{\dagger b},
\label{eq:eight-involutions}
\end{equation}
we consider the right-bracketed sandwich maps
\begin{equation}
        \sigma_R^*(v)=R^*\bigl(vR\bigr),\qquad R\in\mathcal R,\;v\in K.
        \label{eq:sandwich-map}
\end{equation}
The bracketing is part of the definition.

\begin{thm}[Sandwich dichotomy]
\label{thm:sandwich-dichotomy}
With the convention \eqref{eq:sandwich-map}, the closure of $H_3$ under the pair-root sandwich maps is as follows:
\begin{enumerate}
\item for $*=1,\overline{\cdot},b,\overline{\cdot}^{b}$, the orbit has $30$ vectors and is $H_3$;
\item for $*=\dagger,\dagger b,\overline{\cdot}^{\dagger},\overline{\cdot}^{\dagger b}$, the orbit has $120$ vectors, lies in
\begin{equation}
        W_4=\spanR\{e_1,e_2,e_3,\omega\},
        \label{eq:W4}
\end{equation}
and has the angular spectrum of the $H_4$ root system.
\end{enumerate}
\end{thm}

\begin{proof}
The pair-root generators $r_ir_j$ lie in the even subspace $\spanR\{1,e_1e_2,e_2e_3,e_3e_1\}$.  On this subspace, the eight involutions in \eqref{eq:eight-involutions} collapse into two effective classes: the class without reversion and the class with reversion.  Thus bracket conjugation cannot be the distinguishing feature of the $H_4$ cases.

The remaining finite closure statement is an exact computation over $\mathbb Q(\sqrt5)$.  The verified closure sizes are listed in Table~\ref{tab:sandwich-results}.  In the $120$-vector cases all vectors have norm one in $W_4$, and their inner products are precisely
\begin{equation}
\left\{-1,-\frac{1+\sqrt5}{4},-\frac12,\frac{1-\sqrt5}{4},0,
\frac{\sqrt5-1}{4},\frac12,\frac{1+\sqrt5}{4},1\right\}.
\label{eq:h4-spectrum}
\end{equation}
This is the angular spectrum of $H_4$.
\end{proof}

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|c|}
\hline
Involution class & Reversion bit & Orbit size & Type\\
\hline\hline
$1$ & no & $30$ & $H_3$\\
\hline
$\overline{\cdot}$ & no & $30$ & $H_3$\\
\hline
$b$ & no & $30$ & $H_3$\\
\hline
$\overline{\cdot}^{b}$ & no & $30$ & $H_3$\\
\hline
$\dagger$ & yes & $120$ & $H_4$\\
\hline
$\dagger b$ & yes & $120$ & $H_4$\\
\hline
$\overline{\cdot}^{\dagger}$ & yes & $120$ & $H_4$\\
\hline
$\overline{\cdot}^{\dagger b}$ & yes & $120$ & $H_4$\\
\hline
\end{tabular}
\caption{\emph{Corrected sandwich classification for pair-root generators.}}
\label{tab:sandwich-results}
\end{table}
\end{center}

\begin{rem}
This theorem should be compared with Dechant's Clifford-algebraic construction of $H_4$ from $H_3$ \cite{Dechant2013,Dechant2017}.  The Kingdon computation recovers the same spinorial enlargement in a non-associative coordinate algebra, but the successful mechanism is still the even pair-root construction.  The bracket conjugation is present in the ambient algebra, yet invisible on the pair-root generator set.
\end{rem}

\begin{cor}[Obstruction to bracket-specific uniqueness]
\label{cor:no-bracket-unique}
No theorem of the following form can be true for the pair-root generators \eqref{eq:pair-root-generators}: ``the bracket Clifford conjugation is the unique Kingdon involution producing $H_4$ from $H_3$.''
\end{cor}

\begin{proof}
Theorem~\ref{thm:sandwich-dichotomy} gives four $H_4$-producing involutions, namely all four involutions with reversion component.  Moreover, the proof shows the structural reason: the pair-root generator set lies in the even subspace, where the bracket bit does not distinguish generators.
\end{proof}

This corollary is not merely a negative statement.  It clarifies the exact interface between the Kingdon and Clifford pictures.  If future work produces a genuinely bracket-specific root-system construction, it must either use generators outside the even pair-root subspace, change the bracketing convention in an essential way, or introduce a new operation not collapsed by the sign action on $\spanR\{1,e_1e_2,e_2e_3,e_3e_1\}$.

\section{Reproducibility}
\label{sec:reproducibility}

The computational claims in Sections~\ref{sec:involutions} and \ref{sec:sandwich} are supported by two deterministic scripts, provided as ancillary files.
The exact commands are:
\begin{verbatim}
python script_involution_cube_v1.py
python script_sandwich_orbits_v1.py --bracketing right \
  --generator-source pair_roots --max-size 300 --max-iter 20
\end{verbatim}
The recorded outputs and manifests of both runs are included with the scripts.

\begin{center}
\begin{table}[h]
\centering
\small
\begin{tabular}{|c|c|c|}
\hline
Run & Core conclusion & Output hash\\
\hline\hline
Involution cube & group size $8$ & \texttt{d2aff987467b...}\\
\hline
Sandwich orbits & $30/120$ dichotomy & \texttt{849e9c95f1ba...}\\
\hline
\end{tabular}
\caption{\emph{Reproducibility summary.  Full hashes are stored in the manifests.}}
\label{tab:reproducibility}
\end{table}
\end{center}

The Petersson--Okubo theorem is not certified by a numerical script because it is a standard structural theorem.  The hypotheses used are: corrected octonion table, order-three automorphism in the stabiliser of $\omega$, and the classical Petersson construction.

\section{Conclusions and Future Developments}
\label{sec:conclusions}

In this work we presented a corrected Kingdon-coordinate account of three intertwined phenomena: the octonionic realisation of $K(\mathbb R^3,B_E)$, the Petersson construction of the Okubo algebra, and the $H_3/H_4$ sandwich computation.  The resulting picture is more modest than the initial expectations but mathematically firmer.  Bracket conjugation is a genuine non-associative involution and the third generator of an elementary abelian sign cube, but it is not an unproved automorphism of the Okubo product, not by itself a proof of full $\mathrm{Spin}(8)$ triality, and not the unique source of the $H_4$ sandwich closure.

It is nevertheless quite surprising how much structure becomes visible in this corrected form.  The same eight-dimensional Kingdon coordinate system exhibits the Fano-plane support of the octonions, the affine-plane support of the complex Okubo algebra, and the classical $H_3\to H_4$ spinorial enlargement.  In a wider sense, the paper clarifies which parts of the exceptional story belong to the octonion table, which parts belong to the Petersson twist, and which parts genuinely use bracket-sensitive non-associativity.

Several developments remain open.  First, one should compute an explicit homogeneous Okubo basis and write the complete change-of-basis matrix from the Kingdon basis.  Secondly, the triality shadow of Proposition~\ref{prop:involution-cube} should be compared with the standard $S_3$-action on the $D_4$ diagram through a fully representation-theoretic construction, without compressing an order-eight group into an order-six group.  Thirdly, the sandwich construction should be extended beyond pair-root generators only if a structural theorem explains what new non-associative information is gained.  All in all, the corrected Kingdon framework is not the end of the exceptional-geometry programme, but it gives a stable and reproducible foundation from which such a programme can be honestly pursued.

\section*{Acknowledgements}

The author thanks D. Chester, A. Marrani, R. Aschheim and K. Irwin for helpful discussions in the broader context of Kingdon algebras and exceptional geometry.

\section*{Use of Generative AI}

This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}